\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,needspace}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\hypersetup{pdftitle={Exact Banach--Mazur distance for a family of symmetric decagons},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}[section]
\numberwithin{equation}{section}
\PaperTitle{Exact Banach--Mazur distance for a family of symmetric decagons}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{9 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
For the origin-symmetric decagon family \(K_h\) from the finite-scale
centering-gap counterexample and the affine-regular hexagon \(H\), we prove
that the linear Banach--Mazur distance is exactly \(1+h\) for all sufficiently
small \(h>0\). Every optimal sandwich map is the previously exhibited map
composed on the left with a linear symmetry of \(H\). After normalization,
three outer contacts and three inner supporting equalities force the limiting
displacement of any competing map to vanish.
\end{abstract}
\PaperAssuranceStatus{The distance formula and uniqueness statement are
provisional. A written proof, substantive AI reviews of the proof note and
manuscript, and finite exact checks support them. Treating them as established requires
further examination of the continuous argument. No qualified human
mathematical examination or formal proof verification is documented.}

\section{The distance question}
Let \(e_1=(1,0)\), \(e_2=(0,1)\), and
\(H=\operatorname{conv}\{\pm e_1,\pm e_2,\pm(1,1)\}\).
For origin-symmetric bodies we use the untranslated linear convention
\[
 d_{\mathrm{BM}}(K,H)=\inf\{\lambda\ge 1:
        H\subset AK\subset\lambda H,\ A\in\mathrm{GL}_2(\mathbb R)\}.
\]
The finite-scale counterexample \cite[Sections~1--2]{finite} exhibits a
map \(M_h\) with \(H\subset M_hK_h\subset(1+h)H\). The question is whether
another linear map can decrease the outer factor or attain it in a genuinely
different way.

We use only the family and map defined in \cite[(2.1)]{finite}.
The proof does not use that paper's conditional premises or results about
the vertex index.

We work in the coordinates of \(M_hK_h\). Three vertices touch outer
strips, and three supporting forms are tight at vertices of the inner
hexagon. Compactness brings any competing sequence of maps to the identity
after adjustment by a symmetry. The six exact equalities allow us to
subtract the contact values before rescaling the displacements. The
resulting six inequalities admit only the zero displacement.

\begin{theorem}\label{thm:distance}
For all sufficiently small \(h>0\), the decagon \(K_h\) in
\cite[(2.1)]{finite} satisfies \(d_{\mathrm{BM}}(K_h,H)=1+h\).
On that same interval, the optimizing maps are exactly \(A=SM_h\),
where \(S\) is an invertible linear map with \(SH=H\).
\end{theorem}

\section{The six exact contacts}
\label{sec:contacts}
Set \(r=\sqrt2\), \(G=2+r\), \(\gamma=G-9h\),
\(s_0=2-r\), \(s=s_0+5h/4\), and \(\sigma=(1+h)s\). Put
\[
 M_h=\begin{pmatrix}1+h&0\\ \gamma h&1\end{pmatrix},\qquad B_h=M_hK_h .
\]
The five generators of \(B_h\), up to sign, are
\begin{equation}\label{eq:generators}
\begin{aligned}
 E&=(1+h,\gamma h),\\
 C&=(1-h^2/(1-\gamma h),1+h),\\
 U&=e_2,\\
 Z&=(-\sigma,1+h-\sigma),\\
 P&=((1+h)(1-rh),-\gamma((r-1)h+rh^2)).
\end{aligned}
\end{equation}
Indeed, the generators of \(K_h\) in \cite[(2.1)]{finite} are
\(e_1,v,e_2,z,w\), up to sign, with \(v=M_h^{-1}C\) and
\[
 z=(-s,1-s+smh),\qquad m=\gamma-1+1/s,\qquad
 w=(-1+rh,\gamma rh).
\]
Multiplication gives \(M_hz=Z\) and \(-M_hw=P\).

\paragraph{Outer contacts and containment.}
The gauge of \(H\) at \((x,y)\) is
\(\|(x,y)\|_H=\max\{|x|,|y|,|y-x|\}\). The three exact outer contacts are
\begin{equation}\label{eq:outer}
 E_x=C_y=Z_y-Z_x=1+h .
\end{equation}
At \(E\), \(x-y=1+(1-\gamma)h<1+h\) and \(y=O(h)\).
At \(C\), \(x<1\) tends to \(1\) and \(y-x=O(h)\).
At \(U\), the gauge is \(1\), and at \(Z\) both coordinate bounds
have strict slack at \(h=0\). At \(P\), the first coordinate is
\(1+(1-r)h-rh^2\), the second is \(O(h)\), and
\[
 P_x-P_y=1+h+(11-8r)h^2-9rh^3<1+h
\]
since \(11<8r\). By symmetry and convexity, \(B_h\subset(1+h)H\)
for all sufficiently small \(h>0\).

\paragraph{Inner vertices and supporting forms.}
The point \(e_1\) lies on \([E,P]\) with weight \(1/[r(1+h)]\)
on \(P\). The point \((1,1)\) lies on \([E,C]\) with weight
\((1-\gamma h)/(1+h-\gamma h)\) on \(C\).
Both weights lie in \((0,1)\) for small \(h>0\).
Together with \(U\) and the opposite vertices this gives \(H\subset B_h\).

Use the row vectors
\begin{equation}\label{eq:normals}
 n_1=(1,-1/\gamma),\qquad
 n_2=(-h/C_x,1),\qquad
 n_3=(-1+h/\sigma,1).
\end{equation}
The form \(n_1\) equals \(1\) on \(E,P\). Its absolute values on
\(C,U,Z\) are strictly less than \(1\) at \(h=0\). In particular,
its value on \(Z\) tends to \(-s_0-(1-s_0)/G=-r/2\).
The form \(n_2\) equals \(1\) on \(C,U\) and has strict limiting slack
in absolute value on \(E,Z,P\). The form \(n_3\) equals \(1\) on \(Z,U\)
and has strict limiting slack on \(C\). For the other two generators,
\[
\begin{aligned}
 n_3(-E)&=1+h(1-\gamma-1/s),\\
 n_3(-P)&=1+h+(11-8r)h^2-9rh^3+\frac{h}{s}(-1+rh).
\end{aligned}
\]
The linear coefficients at \(h=0\) are \(-2-3r/2\) and \(-r/2\),
respectively. Thus both values are in \((-1,1)\) for sufficiently small
positive \(h\). The absolute-value tests cover the signed generators.
All three forms therefore have support value \(1\) on \(B_h\), and
\begin{equation}\label{eq:inner}
 n_1(e_1)=n_2(e_2)=n_3(e_2)=1.
\end{equation}

\section{Optimality and uniqueness}
\label{sec:proof}
For a sandwich map \(A\) on \(K_h\), the normalized map is
\(S=AM_h^{-1}\), so \(AK_h=SB_h\). We call \(S\) feasible at factor
\(\lambda\) if \(H\subset SB_h\subset\lambda H\).
Suppose there are arbitrarily small \(h>0\) with
a feasible normalized map at factor at most \(1+h\) that does not
preserve \(H\). Choose a sequence \(h_j\downarrow0\) and corresponding
maps \(S_j\). The two sandwiches imply
\[
 S_jH\subset S_jB_{h_j}\subset(1+h_j)H,\qquad
 S_j^{-1}H\subset B_{h_j}\subset(1+h_j)H .
\]
Because \(H\) contains a Euclidean ball and is bounded, the operators
\(S_j\) and their inverses have uniformly bounded norms.
Pass to a subsequence where both converge. Their limits are inverse
to each other, and each maps \(H\) into \(H\). Thus the limit \(S_*\)
of the maps satisfies \(S_*H=H\).
Left composition with \(S_*^{-1}\) preserves the normalized sandwich,
since it preserves both \(H\) and \((1+h_j)H\). This adjustment works
also for an orientation-reversing symmetry. Relabel the adjusted maps
as \(S_j\); they tend to the identity and each differs from it.

\paragraph{Rescale using exact contacts.}
Let \(\rho_j=\|S_j-I\|_{\mathrm F}>0\), where the norm is the
Frobenius norm. Put \(D_j=(S_j-I)/\rho_j\) and take a further
subsequence with \(D_j\to D=\begin{pmatrix}u&v\\w&t\end{pmatrix}\).
Then \(\|D\|_{\mathrm F}=1\) and
\(S_j^{-1}=I-\rho_jD_j+O(\rho_j^2)\), with uniform remainder because
\(\|D_j\|_{\mathrm F}=1\).

Test \(S_jE,S_jC,S_jZ\) against \(x,y,y-x\), respectively.
Subtract \eqref{eq:outer} at \(h_j\) and divide by \(\rho_j\).
The limiting contact points are \(e_1,(1,1),(-s_0,1-s_0)\).
The inequalities become
\begin{equation}\label{eq:outerlimit}
 u\le0,\qquad w+t\le0,\qquad
 s_0(u-w)+(1-s_0)(t-v)\le0 .
\end{equation}
Next, \(S_j^{-1}e_i\in B_{h_j}\) for \(i=1,2\).
Apply \(n_1\) at the first point and \(n_2,n_3\) at the second.
Their respective limits are \((1,-1/G)\), \((0,1)\), and \((-1,1)\).
Subtract \eqref{eq:inner} at \(h_j\), divide by \(\rho_j\), and use the
inverse expansion. For example, the first limit is
\((1,-1/G)(-D e_1)\le0\). The three inequalities are
\begin{equation}\label{eq:innerlimit}
 w\le Gu,\qquad t\ge0,\qquad t-v\ge0 .
\end{equation}
The key point is that the subtracted values are exact at each \(h_j\).
After division the only
inverse remainder is \(O(\rho_j)\), so the argument applies at every
relative rate of \(h_j\) and \(\rho_j\).

Now \(u-w\ge(1-G)u\ge0\), and \(t-v\ge0\).
Since \(0<s_0<1\), the third inequality in \eqref{eq:outerlimit}
forces \(u=w\) and \(t=v\).
The bounds \(u\le0\) and \(u=w\le Gu\) give \(u=w=0\).
Then \(w+t\le0\) and \(t\ge0\) give \(t=v=0\).
This contradicts \(\|D\|_{\mathrm F}=1\).

Thus on one common small-\(h\) interval every feasible \(S\) at
factor at most \(1+h\) preserves \(H\).
Such a symmetry preserves the gauge of \(H\), since
\(S(\lambda H)=\lambda H\) for every \(\lambda>0\).
In particular \(SE\) has gauge \(1+h\), which excludes a smaller factor.
The identity is feasible at \(1+h\), so the infimum is at most \(1+h\).
If it were smaller, the definition of infimum would give a feasible
factor strictly below \(1+h\). Finally, every symmetry of \(H\)
preserves both inclusions at \(1+h\), and returning to \(A=SM_h\)
gives exactly the claimed maps. This proves Theorem~\ref{thm:distance}.

\Needspace{12\baselineskip}
\section{Scope, further extensions, and assurance}
\paragraph{Scope and further directions.}
The distance excess \(\delta(K_h)=d_{\mathrm{BM}}(K_h,H)-1\) is
exactly \(h\); its second-order correction vanishes.
The compactness argument gives an existential neighborhood.
In the cubic lower bound for the excess of the centering gap over
\(\delta(K_h)^2/4\) in \cite{finite}, the parameter \(h\) is therefore
exactly the distance excess. The exact unrestricted vertex-index
minimum remains open.

\paragraph{Research standard, status and verification.}
This provisional analytic candidate follows the author's published
\emph{AI Assisted Mathematical Research Public Release Standard}
(AIM-R), version 2.6, editorial edition 2 \cite{aimr}, and its
organization and readability companion \cite{guide}.
The Verification and Reproducibility Report in the support ZIP
maps the exact algebra checks to Section~\ref{sec:contacts} and
the limiting inequalities. The written argument supplies compactness
and the common small-parameter quantifier.

\paragraph{AI assistance and actual human assessment.}
The author directed the investigation. Codex developed the contact and
compactness argument, prepared exact checks and drafted the manuscript.
ChatGPT performed a briefed adversarial AI review of both claims in
the proof note. Claude (Anthropic) performed substantive adversarial
AI review of the complete manuscript. No qualified human mathematical
examination or formal proof verification is documented.

\paragraph{Tools and supporting material.}
The support ZIP includes the article source, exact replay and review record.
The companion report is in its \texttt{report/} directory. Its filename is
\par\smallskip
\noindent{\small\nolinkurl{PLANAR_DECAGON_METRIC_EXACT_VERIFICATION_REPORT_V1_20261109.pdf}}.

\paragraph{Reuse and corrections.}
Original material is offered under CC0 1.0. Third-party material
retains its own terms. Corrections may be submitted at
\url{https://tally.so/r/XxVr70}.

\end{document}